\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
\fi
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,microtype,xcolor,booktabs,tikz,needspace,placeins}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\journaldoi}[2]{\href{#2}{doi:\nolinkurl{#1}}.}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\Int}{int}
\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\AtBeginDocument{{\small\check@mathfonts}}
\makeatother

\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\NN}{\widetilde N}
\newcommand{\diff}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\voct}{v_{\mathrm{oct}}}
\newcommand{\GG}{\widehat\Gamma}
\DeclareMathOperator{\Aff}{Aff}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\dev}{dev}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Deck}{Deck}
\definecolor{pblue}{HTML}{174F86}
\definecolor{pred}{HTML}{AB4126}
\definecolor{pgray}{HTML}{555C62}
\definecolor{pblack}{HTML}{1B1D20}
\tikzset{guide/.style={draw=pgray,line width=.45pt,dash pattern=on 3pt off 2.5pt},
 edgeink/.style={draw=pblack,line width=.57pt},
 object/.style={draw=pblue,line width=1.03pt},
 marked/.style={draw=pred,line width=1.14pt},
 tip/.style={-{Stealth[length=5.4pt,width=4pt]}},
 dotmark/.style={circle,fill=pblack,inner sep=1.58pt},
 hollow/.style={circle,fill=white,draw=pred,line width=.8pt,inner sep=1.7pt}}
\hypersetup{pdfsubject={Affine structures and simplicial volume},
  pdfkeywords={affine manifold, simplicial volume, holonomy, developing map, three-torus},
  pdftitle={A closed affine three-manifold with positive simplicial volume},
  pdfauthor={Xueyuan Wan}}
\title[Affine manifolds and simplicial volume]
{A closed affine three-manifold with positive simplicial volume}

\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}
\date{}
\subjclass[2020]{Primary 53A15; Secondary 57R19, 57K35}
\keywords{Affine manifold, simplicial volume, developing map, holonomy, link
exterior}
\begin{document}

\begin{abstract}
We construct a closed affine three-manifold with positive simplicial
volume. This disproves a conjecture of Carri\`ere, later formulated
by Bucher, Connell and Lafont. We remove open tubes around six
circles in the three-torus and glue two copies of the resulting
manifold along their boundaries. The linear holonomy is diagonal
and the developing map is surjective but not injective.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $X$ be a compact connected oriented $n$-manifold, $n\ge1$.
The size of a real fundamental cycle is the sum of the absolute
values of its coefficients. The infimum of these sums is the
\emph{simplicial volume}, or $\ell^1$-seminorm of the fundamental
class \cite[\S\S0.2 and~1.1]{Gro},
\[
 \|X,\partial X\|=\inf_{[c]=[X,\partial X]}\|c\|_1,\qquad
 \left\|\sum_s a_s s\right\|_1=\sum_s |a_s|.
\]
Here $c$ ranges over real relative fundamental cycles and $s$ over
distinct singular simplices whose images are not contained in
$\partial X$. Write $\|X\|$ when $\partial X=\varnothing$.

An \emph{affine structure} on a manifold without boundary is a
smooth atlas in which every change of coordinates is locally
an invertible linear map followed by a translation. These maps
form the affine group
\[
   \Aff(\R^n)=\{v\mapsto Av+b\mid A\in\mathrm{GL}(n,\R),\ b\in\R^n\}.
\]
On an affine manifold $X$ these derivatives are locally constant,
so $TX$ is a flat vector bundle. For $X$ closed and oriented,
the bound on the Euler class of a flat bundle
\cite[Theorem~14.51]{Lueck} gives
\begin{equation}\label{eq:euler}
 |\chi(X)|=|\langle e(TX),[X]\rangle|
       \le\|e(TX)\|_\infty\,\|X\|\le 2^{-n}\|X\|.
\end{equation}
Here $\|\cdot\|_\infty$ is the infimum of the sup norms of real
cocycles representing the class. Thus the following conjecture
would imply Chern's conjecture that every closed affine manifold
of positive dimension has Euler characteristic zero. For a
nonorientable component, one applies \eqref{eq:euler} to its
orientation double cover, whose Euler characteristic is twice
that of the component.

\begin{conjecture}[Carri\`ere, Bucher--Connell--Lafont]\label{conj:vanish}
Every closed connected oriented affine manifold $X$ of positive
dimension has $\|X\|=0$.
\end{conjecture}

Carri\`ere \cite[\S3.2, p.~17]{Carriere} proposed this conjecture in
his 1987--1988 survey. L\"uck \cite[Question~14.53]{Lueck} later asked
which closed affine manifolds have vanishing simplicial volume.
Bucher, Connell and Lafont \cite[p.~1288]{BCL} formulated the same
conjecture. See also \cite[p.~1]{LR} and \cite[Conjecture~1.2]{CM}.

\subsection{The main results}
Write $\T^n=(\R/\Z)^n$. Our counterexample to
Conjecture~\ref{conj:vanish} starts with six disjoint circles
in $\T^3$, two in each coordinate direction. A star marks the
coordinate that varies freely.
\begin{equation}\label{eq:link}
\begin{array}{c|ccc@{\qquad}c|ccc}
    &x&y&z&&x&y&z\\ \hline
 X_+& *&1/4&0       &X_-& *&3/4&1/2\\
 Y_+& 0&*&1/4       &Y_-& 1/2&*&3/4\\
 Z_+& 3/4&0&*       &Z_-& 1/4&1/2&*
\end{array}
\end{equation}
For instance, $X_+$ consists of the points $(x,1/4,0)$ with
$x\in\R/\Z$. Remove disjoint open tubes around the six circles.
The remaining manifold $N$, called their \emph{exterior}, has
six boundary tori. Take two copies of $N$ with opposite orientations
and identify corresponding points on their boundaries. The result
is the \emph{double}
\[
                 M=N\cup_{\id_{\partial N}}(-N).
\]
Here $-N$ denotes $N$ with its orientation reversed.
Let $v_3$ and $\voct$ be the volumes of the regular ideal tetrahedron
and octahedron, respectively, in hyperbolic three-space of curvature $-1$.

\begin{theorem}\label{thm:main}
The closed connected oriented three-manifold $M$ admits a real affine structure
with diagonal linear holonomy. Its simplicial volume satisfies
\begin{equation}\label{eq:volume}
           \|M\|=2\|N,\partial N\|\ \geq\ \frac{8\voct}{v_3}>0 .
\end{equation}
Moreover, $M$ fibers over the circle with fiber a closed orientable surface of
genus seven. In particular, $M$ is aspherical.
\end{theorem}

To describe the affine structure in Theorem~\ref{thm:main},
fix a chart on a connected affine manifold $X$ without boundary
and continue its coordinates along paths. On the universal
cover this gives a well-defined local diffeomorphism, the
\emph{developing map}. Going around a loop in $X$ changes
the coordinates by an affine map. Together these changes give
the \emph{holonomy representation},
\[
 \dev:\widetilde X\longrightarrow\R^n,\qquad
 h:\pi_1(X)\longrightarrow\Aff(\R^n),\qquad \dev(gv)=h(g)\dev(v).
\]
The last identity says that moving by $g$ on the universal
cover amounts to applying $h(g)$ in affine coordinates. Changing
the initial chart conjugates $h$. The linear parts of the maps
$h(g)$ form the \emph{linear holonomy}. We identify a translation
$T_w:v\mapsto v+w$ with its vector $w$.

\begin{theorem}\label{thm:onto}
For the affine structure constructed in the proof of
Theorem~\ref{thm:main}, the translation subgroup
$h(\pi_1(M))\cap\R^3$ is dense in $\R^3$ and $\ker h$ is nonamenable.
The developing map is surjective and is not injective.
\end{theorem}

Bucher, Connell and Lafont \cite[Main Theorem]{BCL} proved that
a closed aspherical affine manifold has zero simplicial volume
if $h$ is faithful and its image contains a nonidentity
translation. Faithfulness means that $\ker h$ is trivial.
Theorems~\ref{thm:main} and~\ref{thm:onto} show that this
hypothesis is essential even when the translations are dense.

An affine structure is \emph{complete} if $\dev$ is a diffeomorphism
onto $\R^n$. In this case $\pi_1(X)$ acts freely and properly
discontinuously on $\R^n$ with quotient $X$. For closed $X$ the
Auslander conjecture predicts that $\pi_1(X)$ is virtually
solvable, meaning that it has a solvable subgroup of finite index.
By Fried and Goldman \cite[Theorem~2.1(b)]{FG} in dimension three,
Abels, Margulis, Slutsky and Soifer \cite[Theorem~1.2]{AMSS} in
dimensions at most six, and Gromov \cite[\S3.1, p.~40]{Gro}, we have
\[
 \substack{X\text{ closed, affine and complete}\\ 1\le\dim X\le6}
 \Longrightarrow \pi_1(X)\text{ virtually solvable}
 \Longrightarrow \pi_1(X)\text{ amenable}
 \Longrightarrow \|X\|=0 .
\]
Since $\|M\|>0$, the manifold $M$ admits no complete affine
structure. In any dimension, Casali and Moraschini
\cite[Corollary~1.4]{CM} proved that a closed connected oriented
complete affine manifold has zero simplicial volume if its
fundamental group contains an infinite amenable normal subgroup.

For closed affine manifolds, Kostant and Sullivan \cite{KS}
proved Chern's conjecture in the complete case, and Klingler
\cite[Theorem~1.5]{Kli} proved it in the presence of a parallel
volume form. Our example
has $\chi(M)=0$ by Poincar\'e duality, as does every closed
oriented three-manifold.

Theorem~\ref{thm:onto} shows that a closed affine manifold can
be incomplete even when its developing map is surjective, a
possibility left open in \cite[p.~502]{FGH} and
\cite[Remark~2.9(a)]{GH}. In our example every point of $\R^3$
has more than one preimage.

\subsection{Outline of the proof}
We first estimate the simplicial volume of the double. To put
affine charts across the six gluing tori we will use the symmetries
of the circles twice. 

\step{The topology of the double}
Doubling $N$ along its boundary tori doubles the relative
simplicial volume. Filling in the tube around $Z_-$ cannot
increase it. This filling gives the exterior $N_5$ of the other
five circles. Its interior decomposes into four regular ideal
octahedra, so hyperbolic proportionality gives
\[
 \tfrac12\|M\|=\|N,\partial N\|\ge\|N_5,\partial N_5\|
                              =4\voct/v_3.
\]
Each level of $x+y+z$ in $\T^3$ is a torus meeting every circle
once. Removing the tubes cuts out six disks. Doubling this surface
gives a closed surface of genus seven. In Section~\ref{sec:top}
we smooth the fibration across the gluing tori.

\step{Why the holonomy must change}
The coordinates inherited from $\T^3$ send a lifted boundary
torus to a cylinder. Using them on both copies would fold one
side onto the other. Our idea is to send the boundary into a
plane, so that reflection fixes the boundary pointwise and
exchanges the two sides.
For a related gluing in convex projective geometry see
Ballas, Danciger and Lee \cite[Theorem~1.4]{BDL}.

For example, we want the lifted boundary around $X_+$ to lie
in a plane $x=p_x$. The \emph{longitude}, a loop running once
along the tube, acts by $x\mapsto x+1$ and moves the plane to
$x=p_x+1$. We deform this translation to $x\mapsto p_x+a(x-p_x)$
with multiplier $a>1$, which preserves the plane. We contract
the other two directions and reverse these choices for $X_-$.
The six choices must satisfy all the relations in $\pi_1(N)$.

\step{Using symmetry to construct the deformation}
For each parallel pair of circles, combine a half-turn about
either circle with a translation by half a period along it.
The three resulting involutions generate a free action of
$K\simeq(\Z/2)^2$ on $N$. Write $\chi_i(g)$ for the sign with
which $g\in K$ acts on the $i$-th coordinate direction.

We assign affine maps to the edges of a two-dimensional
deformation retract of $N$. On each triangle the map from
vertex $2$ to vertex $0$ must agree with the composition along
the path through vertex $1$. When $g\in K$ moves an edge, we
require the multiplier in coordinate $i$ to stay the same and
the translation part to pick up the sign $\chi_i(g)$.

In the linearized equations, adjusting the translation parts
corrects the errors that are coboundaries. By symmetry, the
remaining error in coordinate $i$ lies in the part of $H^2(N)$
that transforms by $\chi_i$. Lemma~\ref{lem:cup} shows that
this space is a line,
\[
 H^2(N)=H^2(N)^K\oplus\bigoplus_{i=x,y,z}H^2(N)_{\chi_i},
 \qquad \dim H^2(N)_{\chi_i}=1 .
\]
Varying the logarithm of the multiplier in the direction of
the invariant class $\nu_i$ of Lemma~\ref{lem:period} contributes
the cup product $\nu_i\smile[\diff x_i]$, which spans this line.
Thus one extra parameter per coordinate suffices. The implicit
function theorem gives a deformation with parameter $\eps$ and
the first-order rates prescribed in Section~\ref{sec:sym}
(Proposition~\ref{prop:deform}).

\step{Using symmetry to control the fixed points}
For $X_+$, choose a lifted collar with cylinder axis
$(y,z)=(1/4,0)$. The deformed longitude has a unique fixed
point $p=(p_x,p_y,p_z)$. As in Section~\ref{sec:collar}, lift
the half-turn so that it shifts both circle coordinates by $1/2$.
It commutes with the longitude, so its holonomy also fixes $p$.
At $\eps=0$ it sends $(y,z)$ to $(1/2-y,-z)$. The transverse
multipliers stay close to $-1$, so $(p_y,p_z)$ stays close to
$(1/4,0)$ even as $|p_x|\to\infty$ (Lemma~\ref{lem:centers}).

This estimate lets us match the new coordinates to those in
the interior. At the boundary, motion along the tube contracts
both transverse coordinates toward $(p_y,p_z)$ in the plane
$x=p_x$, while radial motion is normal to the plane. The opposite axial and transverse rates keep the
Jacobian positive throughout the collar, and reflection extends
the charts across the seam.

\step{The developing image}
The fixed points for $X_+$ and $Y_+$ differ in all three
coordinates. The commutator of the two longitude holonomies
is a translation with three nonzero components. In
Section~\ref{sec:hol} we conjugate it by powers of a diagonal
map that contracts the coordinates at different rates. This
gives three independent translation vectors as short as we wish.
Their integer combinations approximate any vector in $\R^3$.
By equivariance, translates of one open ball in the developing
image therefore fill $\R^3$.

The holonomy group is amenable because its linear parts commute.
Since $\|M\|>0$, the fundamental group is nonamenable. Thus
$\ker h$ is nonamenable. Each nonidentity element of $\ker h$
moves every point of $\widetilde M$ without changing its image
under $\dev$.
\subsection{Notation}
Homology and cohomology have real coefficients unless indicated
otherwise. The indices $i,j,k,d$ range over $x,y,z$, with $x_x=x$,
$x_y=y$, $x_z=z$. Unless otherwise specified, $(i,j,k)$ is cyclic.
For $a\in H^1(N)$ and a loop $\gamma$ we write
$a(\gamma)=\langle a,[\gamma]\rangle$.

\FloatBarrier

\section{The exterior of the six circles}\label{sec:top}

A straight closed geodesic in the flat torus $\T^3$ is called a
\emph{rod}. Write $R_{x,\pm}=X_\pm$, $R_{y,\pm}=Y_\pm$ and
$R_{z,\pm}=Z_\pm$ for the six rods in \eqref{eq:link}. We orient
each rod by increasing its free coordinate and give $\T^3$ the
orientation $\diff x\wedge\diff y\wedge\diff z$.

To form the exterior $N$, remove an open tube of radius $r_0$ around
each rod. Write $T_{i,\sigma}$ for the corresponding boundary torus.
Thus, with $\sigma\in\{+1,-1\}$,
\[
 N=\T^3\setminus\bigcup_{i,\sigma}\{p:\mathrm{dist}(p,R_{i,\sigma})<r_0\},
 \qquad T_{i,\sigma}=\{p:\mathrm{dist}(p,R_{i,\sigma})=r_0\}.
\]
Choose $0<r_0<1/24$. Distinct rods are at least $1/4$ apart, so even
the tubes of radius $3r_0$ are disjoint. This leaves a collar
$r_0\le r\le 3r_0$ around each boundary torus, where $r$ is distance
from the rod. By rescaling $r$ near each rod, we see that $\Int N$
is diffeomorphic to the complement of the six rods. This complement
is connected, since we can perturb a path in $\T^3$ to avoid the rods.

We now compute the simplicial volume of the double $M$ in
terms of the hyperbolic volume of $\Int N$. To fiber $M$ over the
circle, we will double the level surfaces of $x+y+z$ in $N$.

\begin{proposition}\label{prop:top}
The interior of $N$ has a complete finite-volume hyperbolic metric, and
\[
 \|M\|=2\|N,\partial N\|=\frac{2\Vol(\Int N)}{v_3}
                       \ge\frac{8\voct}{v_3}.
\]
The map $x+y+z$ on $N$ can be modified near $\partial N$ to give
a fibration $M\to\R/\Z$ with fiber the closed oriented surface
$\Sigma_7$ of genus seven. In particular $M$ is aspherical.
\end{proposition}

\begin{proof}
\step{Why the complement is hyperbolic}
By Hui's criterion \cite[arXiv v3, Theorem~3.1 and Definition~3.2]{Hui},
we need to check two conditions. First, the rod directions must span
$\R^3$. This holds because all three coordinate directions occur.
Second, no parallel pair may be linearly isotopic in the complement
of the other rods. A linear isotopy slides one rod onto the other by
translation at constant velocity.

Consider such a slide from $X_+$ to $X_-$. The moving rod runs the
full length of the $x$-circle. Its $y$-coordinate must go
from $1/4$ to $3/4$ on $\R/\Z$, so it must pass through either $0$
or $1/2$. At $y=0$ it meets $Z_+$, and at $y=1/2$ it meets $Z_-$.
Changing the height cannot prevent either intersection, since both
$Z$-rods run through every height. The same argument with the
$z$-coordinate shows that the $X$-rods obstruct a slide from $Y_+$
to $Y_-$. With the $x$-coordinate, the $Y$-rods obstruct a slide
from $Z_+$ to $Z_-$. Thus the complement admits a complete
hyperbolic metric.

To check that its volume is finite, apply the upper bound of
Do, Hui and Purcell \cite[arXiv v3, Theorem~3.2]{DHP} with the
two $Z$-rods vertical. The four horizontal directions
$w_a=(p_a,q_a)$ are two copies each of $(1,0)$ and $(0,1)$.
Each term $\gcd(p_a,q_a)-1$ vanishes. In the determinant sum
only the four pairs consisting of one $X$-rod and one $Y$-rod
contribute. Thus
\[
  \Vol(\Int N)\le 8v_3
  \sum_{1\le a<b\le4}|\det(w_a,w_b)|=32v_3.
\]

\step{Filling and doubling}
We can obtain a lower bound for $\|M\|$ by comparing two gluings.
Gluing $N$ to $-N$ along all six tori gives $M$. Gluing back just
the solid torus $V$ removed around $Z_-$ gives the exterior
$N_5=N\cup_{T_{z,-}}V$ of the other five rods. This second operation
is called \emph{meridional filling} because a small circle around
$Z_-$ on $T_{z,-}$ once again bounds a disk in $V$.

In both cases each boundary torus has fundamental group
$\Z^2$, which is amenable. The gluing theorem \cite[Theorem~1.3]{BBFIPP} therefore
bounds the simplicial volume of the result by the sum of the
relative simplicial volumes of the two pieces.

For the filling, the added piece $V=S^1\times D^2$ contributes
zero. Indeed, the self-map $(z,w)\mapsto(z^2,w)$ has degree two,
so $2\|V,\partial V\|\le\|V,\partial V\|$ by functoriality of the
$\ell^1$-seminorm. It follows that
\[
 \|N_5,\partial N_5\|\le \|N,\partial N\|+\|V,\partial V\|
                       = \|N,\partial N\|.
\]

For the double, the gluing theorem gives equality. Its compatibility
condition requires that a loop on a gluing torus be null-homotopic in
one piece exactly when it is null-homotopic in the other. This holds
because we identify the boundaries of two copies of $N$ by the
identity. Reversing orientation preserves simplicial volume, so
\[
 \|M\|=2\|N,\partial N\|\ge 2\|N_5,\partial N_5\|.
\]
Thus it suffices to compute the relative simplicial volume of $N_5$.

\step{The five remaining rods}
Translate all five rods by $(-3/4,0,0)$ so that the only vertical
rod, $Z_+$, passes through the origin. As we go once around the
$z$-circle, the four horizontal rods occur in the order
\[
 \begin{array}{c|cccc}
  \text{height }z&0&1/4&1/2&3/4\\ \hline
  \text{rod}&X_+&Y_+&X_-&Y_-
 \end{array}
\]
At each of these heights we can slide the horizontal rod until its
transverse coordinate is $1/2$ (the $y$-coordinate for an $X$-rod,
the $x$-coordinate for a $Y$-rod). We avoid the vertical rod by
keeping this coordinate away from $0$. The horizontal rods cannot
meet one another because they lie at different heights.

\Needspace{6\baselineskip}
By isotopy extension these slides preserve the diffeomorphism
type of the complement. All five rods follow coordinate directions.
Filling the $X_+$ cusp meridionally gives the complement of the
other four rods, so $\Int N_5$ is a standard parent manifold for
that complement \cite[arXiv v3, Definition~5.2]{DHP}. There is
one vertical rod, and the four horizontal rods alternate between
the $x$- and $y$-directions. By \cite[arXiv v3, Lemma~5.4]{DHP},
$\Int N_5$ is therefore hyperbolic and decomposes into four
regular ideal octahedra. Hence
\[
                  \Vol(\Int N_5)=4\voct.
\]

\step{Comparing the two compactifications}
For $W=N$ or $N_5$ we now have a complete finite-volume
hyperbolic metric on $\Int W$. The proportionality theorem of
Gromov and Thurston \cite[Theorem~2.4, p.~982]{FFM} applies to
the compactification obtained by truncating the cusps. We show
that it has the same relative simplicial volume as $W$.

Denote the two compactifications by $U$ and $U'$ in either order
and identify their oriented interiors. Choose a collar
$\partial U'\times[0,1]$ in $U'$, with the boundary at $t=0$.
The complement of $\partial U'\times[0,1/2)$ in $U'$ is a
compact subset of the common interior. Trim a thin collar from
$U$ so that the remaining copy $U_0$ still contains this subset
in its interior. Then $\partial U_0\subset\partial U'\times(0,1/2)$.

Choose an orientation-preserving diffeomorphism $U\to U_0$.
After including $U_0$ in $U'$, collapse the part of the collar
with $t\le1/2$ onto $\partial U'$. The composite
\[
 U\xrightarrow{\ \cong\ }U_0\hookrightarrow U'
 \xrightarrow{\ \rho\ }U',\qquad
 \rho(y,t)=(y,\max\{0,2t-1\}),
\]
where $\rho$ is the identity off the collar, sends $\partial U$
into $\partial U'$. A point outside the collar has a single
preimage, at which the composite is an orientation-preserving
local diffeomorphism. This map of pairs has degree one, so
$\|U,\partial U\|\ge\|U',\partial U'\|$. Interchanging $U$
and $U'$ gives equality.

\step{From hyperbolic volume to simplicial volume}
We may therefore apply proportionality to the tube exteriors,
\[
   \|W,\partial W\|=\frac{\Vol(\Int W)}{v_3}
   \qquad (W=N\text{ or }N_5).
\]
The four octahedra give $\|N_5,\partial N_5\|=4\voct/v_3$.
Combining this with the gluing calculation yields
\[
 \|M\|=2\|N,\partial N\|=\frac{2\Vol(\Int N)}{v_3}
                       \ge\frac{8\voct}{v_3}.
\]

\step{The fiber in $N$}
Each level set of $f(x,y,z)=x+y+z$ in $\T^3$ is a torus.
Indeed, solving $f=t$ for $z$ gives
\[
 f^{-1}(t)=\{(x,y,t-x-y):(x,y)\in\T^2\}\cong\T^2.
\]
Along each rod, two coordinates are constant and the third goes
once around the circle. For example, on $X_+$ we have $f=x+1/4$.
Thus each rod meets every fiber exactly once. We next check that
each tube cuts one open disk out of the fiber.

Choose a point $(c_i,c_j,c_k)$ on $R_{i,\sigma}$, writing the
coordinates in cyclic order. Let $u\in\R/\Z$ be the coordinate
along the rod with this point as origin. In the normal disk use
polar coordinates $(r,\theta)$, with $\theta\in\R/\Z$ measured
in turns. Then
\begin{equation}\label{eq:cylinder}
 (x_i,x_j,x_k)=(c_i+u,c_j+rC,c_k+rS),\qquad
 (C,S)=(\cos 2\pi\theta,\sin 2\pi\theta).
\end{equation}
On the fiber over $t$ we have
\[
              u=t-c_i-c_j-c_k-r(C+S)\pmod{1}.
\]
Thus each point $(rC,rS)$ of the open disk $r<r_0$ determines
exactly one point of the fiber inside the tube. The intersection is
a disk, so the fiber in $N$ is a torus with six open disks removed.

\Needspace{7\baselineskip}
\step{Doubling the fibers}
Across the seam the radius is $r=r_0+|s|$ in a signed normal
coordinate $s$. To avoid a corner in the graph of $f$, we make
$f$ independent of $r$ near $r_0$. On $r_0\le r\le 2r_0$ put
\[
 \widehat f=c_i+c_j+c_k+u+\widehat r(r)(C+S),\qquad
 \widehat r(r)=
 \begin{cases}r_0&\text{near }r_0,\\ r&\text{near }2r_0,\end{cases}
\]
where $\widehat r$ interpolates smoothly between the two expressions.
Keep $\widehat f=f$ elsewhere. This amounts to precomposing $f$ with
the change of coordinates $u\mapsto u+(\widehat r-r)(C+S)$, which
translates each $u$-circle and leaves $r,\theta$ fixed. In particular,
the fibers are unchanged up to diffeomorphism.

The two copies of $\widehat f$ now give a smooth map on $M$.
It remains a submersion even at the seam, since
$\partial_u\widehat f=1$ on each collar. As $M$ is compact, the
flow of a lift of the unit vector field on the base identifies
nearby fibers and gives local trivializations.

Each fiber $F$ of the resulting bundle is obtained by taking two
copies of the fiber in $N$ and gluing the six pairs of boundary
circles.
Removing six disks lowers the Euler characteristic of a torus from
$0$ to $-6$, and each gluing circle has Euler characteristic zero.
Thus $F$ is a closed connected orientable surface with
\[
       2-2g(F)=\chi(F)=2(-6)=-12,\qquad g(F)=7.
\]
Finally, the fiber $\Sigma_7$ and the base $S^1$ are both
aspherical. For every $q\ge2$, the homotopy exact sequence
\[
        0=\pi_q(\Sigma_7)\longrightarrow\pi_q(M)
             \longrightarrow\pi_q(S^1)=0
\]
gives $\pi_q(M)=0$. Thus $M$ is aspherical.
\end{proof}

\begin{remark}
The six rods in \eqref{eq:link} also appear as the $+\Pi$ packing
in \cite[arXiv v2, Figure~6(a) and Theorem~3.1]{HP}, where Hui and
Purcell proved hyperbolicity. To match the two sets of coordinates,
reparametrize each coordinate circle separately. Choose circle
diffeomorphisms with the following values.
\[
 \begin{array}{c|cccc}
 t & 0 & 1/4 & 1/2 & 3/4\\ \hline
 f_x(t) & 1/2 & 5/8 & 3/4 & 0\\
 f_y(t) & 0 & 1/2 & 5/8 & 7/8\\
 f_z(t) & 0 & 1/2 & 1/4 & 1/8
 \end{array}
\]
The prescribed values preserve cyclic order for $f_x,f_y$ and
reverse it for $f_z$. For example, $Z_+$ has $(x,y)=(3/4,0)$,
which goes to $(0,0)$, the position of their first vertical rod.
Checking the other five rods in the same way shows that
$f_x\times f_y\times f_z$ sends $Z_+,Z_-,X_+,X_-,Y_+,Y_-$ to
their $R_1,\ldots,R_6$, respectively, as unoriented rods.
\end{remark}

\section{Symmetries and periods}\label{sec:sym}

On a boundary torus we can travel along the rod or wind around it.
We will construct classes in $H^1(N)$ that measure these two motions
and use the symmetries of the rods to compute their periods.

\subsection{The three involutions}
Each of the following isometries combines a half-turn about one
of the rods with a translation by half a period along it.
\begin{equation}\label{eq:turns}
\begin{aligned}
 s_x(x,y,z)&=(x+\tfrac12,\tfrac12-y,-z),\\
 s_y(x,y,z)&=(-x,y+\tfrac12,\tfrac12-z),\\
 s_z(x,y,z)&=(\tfrac12-x,-y,z+\tfrac12).
\end{aligned}
\end{equation}
For instance, $s_x$ shifts $x$ by $1/2$ and rotates the $(y,z)$-torus
by a half-turn about $(1/4,0)$, the projection of $X_+$. The point
$(3/4,1/2)$ corresponding to $X_-$ is also fixed by this rotation.

Modulo one, $s_i^2=1$ and $s_i s_j=s_k$ for cyclic $(i,j,k)$.
Thus $K=\{1,s_x,s_y,s_z\}\simeq(\Z/2)^2$. Each $s_i$ acts freely
because it shifts $x_i$ by $1/2$, and preserves orientation because
it reverses two coordinate directions.

Let $\chi_i(g)=1$ if $g$ preserves the $i$-direction and $-1$ if
it reverses it. This sign also tells us whether $g$ interchanges
the two $i$-rods. By \eqref{eq:turns} and \eqref{eq:link},
\begin{equation}\label{eq:action}
 \diff g=\diag(\chi_x(g),\chi_y(g),\chi_z(g)),\qquad
 gR_{i,\sigma}=R_{i,\chi_i(g)\sigma}\quad(g\in K).
\end{equation}
The second identity concerns the rods as sets. Their chosen
orientations are reversed when $\chi_i(g)=-1$. Since the
isometries permute the tubes, $K$ preserves $N$.
On the tube about either $i$-rod,
$s_i$ reverses both transverse displacements from the axis. In the
coordinates of \eqref{eq:cylinder} this adds half a turn to $\theta$,
so
\begin{equation}\label{eq:half}
              s_i(u,r,\theta)=(u+\tfrac12,r,\theta+\tfrac12).
\end{equation}

On $T_{i,\sigma}$ the \emph{longitude} $\ell_{i,\sigma}$ follows the
rod by increasing $u$ by one at fixed $\theta$. The \emph{meridian}
$m_{i,\sigma}$ runs around the rod by increasing $\theta$ by one at
fixed $u$. In this order the loops give the boundary orientation.
Indeed, the outward normal of $N$ points into the removed tube,
so it is $-\partial_r$, and
\[
 \iota_{-\partial_r}
 (2\pi r\,\diff u\wedge\diff r\wedge\diff\theta)
       =2\pi r\,\diff u\wedge\diff\theta.
\]

To see how $g$ acts on these loops, put $\sigma'=\chi_i(g)\sigma$.
The longitude picks up the sign $\chi_i(g)$ of the axial direction.
For the meridian, the sign is the determinant of the action on the
normal plane, namely $\chi_j(g)\chi_k(g)$. Since $g$ preserves the
orientation of $\T^3$, we have
$\chi_i(g)\chi_j(g)\chi_k(g)=1$, so $\chi_j(g)\chi_k(g)=\chi_i(g)$.
Thus the two loops transform with the same sign in $H_1(T_{i,\sigma'})$,
\[
 g_*[\ell_{i,\sigma}]=\chi_i(g)[\ell_{i,\sigma'}],\qquad
 g_*[m_{i,\sigma}]=\chi_i(g)[m_{i,\sigma'}].
\]

\subsection{Invariant periods}
The \emph{period} of a class $[\omega]\in H^1(N)$ along a loop
$\gamma$ is $\int_\gamma\omega$. Consider the coordinate classes
$\alpha_d=[\diff x_d]$. Although $x_d$ is defined only modulo one,
its local real lifts differ by integer constants, so their
differentials agree. The period $\alpha_d(\gamma)$ is the net change
of a real lift of $x_d$ along $\gamma$, or equivalently the winding
number of its $d$-th coordinate.

A longitude winds once in its own coordinate direction. A meridian
bounds a disk in the original torus $\T^3$, so all its coordinate
winding numbers vanish. Also, $g$ changes $x_d$ to $\chi_d(g)x_d$
plus a constant. Hence
\[
 \alpha_d(\ell_{i,\sigma})=\delta_{di},\qquad
 \alpha_d(m_{i,\sigma})=0,\qquad g^*\alpha_d=\chi_d(g)\alpha_d.
\]
We now construct classes that detect the meridians and are fixed
by every $g\in K$. In the two period matrices below, the row
specifies the class and the column specifies the direction of the rod.

\begin{lemma}\label{lem:period}
There exist $\nu_x,\nu_y,\nu_z\in H^1(N)^K$ with
\begin{equation}\label{eq:nu}
 \big(\nu_d(m_{i,\sigma})\big)_{di}=\sigma I_3,\qquad
 \big(\nu_d(\ell_{i,\sigma})\big)_{di}=\sigma Q,\qquad
 Q=\frac12\begin{pmatrix}0&-1&-1\\-1&0&1\\-1&1&0\end{pmatrix}.
\end{equation}
In particular, every $T_{i,\sigma}\hookrightarrow N$ is
$\pi_1$-injective.
\end{lemma}

\begin{proof}
\step{Projecting along the rods}
Fix a cyclic ordering $(i,j,k)$. Projecting $\T^3$ along the
$i$-direction sends the two $i$-rods to points $p_+$ and $p_-$.
Since we removed both rods, the restriction to $N$ gives a map
\[
 \pi_i:N\longrightarrow S=\T^2\setminus\{p_+,p_-\},\qquad
 (x_i,x_j,x_k)\longmapsto(s,t)=(x_j,x_k).
\]
For example, when $i=z$ we are looking down the $z$-axis.
The two vertical rods become the punctures $p_+=(3/4,0)$ and
$p_-=(1/4,1/2)$ in Figure~\ref{fig:period}(a). The $X$-rods
project to horizontal circles and the $Y$-rods to vertical circles.

\step{Choosing the periods around the punctures}
Take a small counterclockwise circle $c_\sigma$ about $p_\sigma$.
Removing the punctured disk inside each $c_\sigma$ leaves the
homotopy type unchanged.
Cut along a horizontal and a vertical circle avoiding the disks
to obtain a square with two holes. Join the holes to two distinct
corners of the square by disjoint arcs, one per hole. Cutting
along the arcs leaves a disk. The two coordinate circles and
$c_+,c_-$ generate $H_1(S)$, with a single relation
\[
                         [c_+]+[c_-]=0.
\]
Indeed, all four corners are identified when we reglue the
square, so the two joining arcs form a tree. Contracting it
leaves one vertex, four edges and one face. In the cellular
boundary of the face the opposite edges of the square cancel,
leaving the two clockwise circles.
Since $H^1(S)$ is dual to $H_1(S)$,
we can prescribe any periods satisfying this relation. Choose
$\beta\in H^1(S)$ with $\beta(c_+)=1$ and $\beta(c_-)=-1$.

Since the symmetries act separately on each coordinate and preserve
the pair of punctures, they induce an action on $S$. Averaging gives
the $K$-invariant class
\[
                 \bar\beta=\tfrac14\sum_{g\in K}g^*\beta .
\]
Indeed, pulling back by any element of $K$ simply permutes the
summands. The prescribed periods survive averaging because a symmetry
that exchanges the punctures also reverses the small circles. The
two signs cancel, giving
\[
 (g^*\beta)(c_\sigma)
   =\langle\beta,g_*[c_\sigma]\rangle
   =\chi_i(g)\,\beta(c_{\chi_i(g)\sigma})
   =\chi_i(g)^2\sigma=\sigma .
\]

\step{Pulling back to the exterior}
Set $\nu_i=\pi_i^*\bar\beta$. The projection is $K$-equivariant,
so $\nu_i$ is $K$-invariant. To compute $\nu_i$ on any loop, we
need only evaluate $\bar\beta$ on its projection. The meridian
$m_{i,\sigma}$ projects to a counterclockwise circle about $p_\sigma$,
while $\ell_{i,\sigma}$ projects to a point. The other four meridians
project to short segments traversed back and forth. Thus
\[
 \nu_i(m_{d,\sigma})=\sigma\delta_{id},\qquad
 \nu_i(\ell_{i,\sigma})=0.
\]
This gives the first matrix in \eqref{eq:nu} and the diagonal of $Q$.

\step{The periods of vertical and horizontal circles}
It remains to evaluate $\nu_i$ on the longitudes in the other two
directions. In $S$ each such longitude projects to a circle homotopic
to the projection of its rod. Indeed, the projected rod stays at
least $1/4$ from both punctures, and the longitude shifts it by at
most $r_0$.

Let $V_s$ be the vertical circle at fixed $s$, oriented upwards,
and $H_t$ the horizontal circle at fixed $t$, oriented to the right.
Whenever these circles avoid the punctures, write
\[
                  J(s)=\bar\beta(V_s),\qquad I(t)=\bar\beta(H_t).
\]
Sliding a circle without crossing a puncture gives a homotopy,
so its period is constant until it reaches a puncture.

Write $p_+=(s_+,t_+)$. By \eqref{eq:link},
$p_-=p_++(1/2,1/2)$ modulo $\Z^2$. Fix $0<h<1/2$ and consider
the vertical strip $s_+-h\le s\le s_++h$ and the horizontal strip
$t_+-h\le t\le t_++h$, taking each interval in $\R$ and then
reducing modulo one. Both strips contain $p_+$ and miss $p_-$.

Remove a disk about $p_+$ small enough to lie inside both strips.
With the orientation $\diff s\wedge\diff t$, the right edge of the
vertical strip points up and the left edge points down. The bottom
edge of the horizontal strip points right and the top edge points
left. In both strips the boundary of the hole runs clockwise, so
it represents $-[c_+]$. The boundary relations in $H_1(S)$ are
\[
 \begin{aligned}
 [V_{s_++h}]-[V_{s_+-h}]-[c_+]&=0,\\
 [H_{t_+-h}]-[H_{t_++h}]-[c_+]&=0 .
 \end{aligned}
\]
Since $\bar\beta(c_+)=1$, evaluating on these relations gives
\[
 J(s_++h)-J(s_+-h)=1,\qquad I(t_++h)-I(t_+-h)=-1.
\]

\step{Why the periods are $\pm1/2$}
The strips determine the differences of the periods. The half-turn
determines their sums. On $S$ the map $s_i$ acts by
$(s,t)\mapsto(2s_+-s,2t_+-t)$. It takes the upward circle on the
right to the downward circle on the left, and likewise reverses
the direction of the horizontal circles as it interchanges them.
Invariance of $\bar\beta$ therefore gives
\[
 J(s_++h)+J(s_+-h)=0,\qquad I(t_++h)+I(t_+-h)=0.
\]
Solving for the two periods on either side of the puncture yields
\[
             J(s_+\pm h)=\pm\tfrac12,\qquad
             I(t_+\pm h)=\mp\tfrac12.
\]
As $0<h<1/2$ varies, the two signs describe the two open
arcs between the puncture levels on each coordinate circle.
Equivalently, away from these levels we have
\begin{equation}\label{eq:jumps}
 J(s)=\tfrac12\operatorname{sgn}\sin 2\pi(s-s_+),\qquad
 I(t)=-\tfrac12\operatorname{sgn}\sin 2\pi(t-t_+).
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,color=pblack,
  every node/.style={font=\small,inner sep=1.8pt},line join=round,line cap=round]
\begin{scope}[x=4.2cm,y=4.2cm]
  \draw[edgeink] (-.125,-.125) rectangle (.875,.875);
  \foreach \x/\n in {0/+,0.5/-}{
    \draw[object] (\x,-.125)--(\x,.875);
    \draw[object,tip] (\x,.16)--(\x,.32);
    \node[above] at (\x,.89) {$Y_{\n}$};
  }
  \foreach \y/\n in {.25/+, .75/-}{
    \draw[guide] (-.125,\y)--(.875,\y);
    \node[left] at (-.135,\y) {$X_{\n}$};
  }
  \node[hollow] at (.25,.5) {};
  \node[right] at (.27,.5) {$Z_-$};
  \node[hollow] at (.75,0) {};
  \node[above left] at (.75,.01) {$Z_+$};
  \draw[edgeink,tip] (.58,.875)--(.79,.875) node[midway,above] {$x$};
  \draw[edgeink,tip] (.875,.25)--(.875,.46) node[midway,right] {$y$};
  \node[below] at (.375,-.17) {(a) Projection to $(x,y)$};
\end{scope}
\begin{scope}[shift={(6.42,1.575)},x=6.2cm,y=2.32cm]
  \draw[edgeink,tip] (-.055,0)--(1.08,0) node[right] {$x$};
  \draw[edgeink,tip] (0,-.78)--(0,.86) node[above] {$J(x)$};
  \draw[guide] (.25,-.5)--(.25,.5) (.75,-.5)--(.75,.5);
  \draw[marked] (0,.5)--(.25,.5) (.25,-.5)--(.75,-.5) (.75,.5)--(1,.5);
  \node[left] at (-.02,.5) {$1/2$};
  \node[left] at (-.02,-.5) {$-1/2$};
  \foreach \x in {.25,.75}{
     \node[hollow] at (\x,.5) {};
     \node[hollow] at (\x,-.5) {};
  }
  \foreach \x/\y in {0/.5,.5/-.5,1/.5}{\node[dotmark] at (\x,\y) {};}
  \node[below left] at (0,0) {$0$};
  \node[above left] at (.25,0) {$1/4$};
  \node[above] at (.5,0) {$1/2$};
  \node[above left] at (.75,0) {$3/4$};
  \node[below] at (1,0) {$1$};
  \node[below] at (.5,-.99) {(b) The $y$-period of $\nu_z$};
\end{scope}
\end{tikzpicture}
\caption{The $z$-row of $Q$. In (a) the half-turn about $Z_+$
takes the upward circle at $x=0$ to the downward circle at $x=1/2$.
In (b) the two upward periods are $J(0)=1/2$ and $J(1/2)=-1/2$.}
\label{fig:period}
\end{figure}

\Needspace{7\baselineskip}
\step{Reading off the rows of $Q$}
Take $i=z$ as in Figure~\ref{fig:period}. The vertical strip
$1/2\le x\le 1$ contains $p_+=(3/4,0)$ and no other puncture.
Since $x=1$ and $x=0$ give the same circle, the jump and the
half-turn give $J(0)-J(1/2)=1$ and $J(0)+J(1/2)=0$.
Similarly, the horizontal strip $-1/4\le y\le1/4$ gives
$I(1/4)-I(3/4)=-1$ and $I(1/4)+I(3/4)=0$.
Now $X_+$ projects to $y=1/4$ and $Y_+$ to $x=0$, so the last
row of $Q$ is
\[
 Q_{zx}=I(1/4)=-\tfrac12,\qquad
 Q_{zy}=J(0)=\tfrac12,\qquad Q_{zz}=0.
\]
In general $R_{j,+}$ projects to a horizontal circle and $R_{k,+}$
to a vertical one. Thus $Q_{ij}=I(t(R_{j,+}))$ and
$Q_{ik}=J(s(R_{k,+}))$. Substitution in \eqref{eq:jumps} gives
\[
 \begin{array}{c|c|cc|cc}
 (i,j,k)&(s_+,t_+)&t(R_{j,+})&s(R_{k,+})&Q_{ij}&Q_{ik}\\ \hline
 (x,y,z)&(1/4,0)&1/4&0&-1/2&-1/2\\
 (y,z,x)&(1/4,0)&3/4&0& 1/2&-1/2\\
 (z,x,y)&(3/4,0)&1/4&0&-1/2& 1/2
 \end{array}
\]
For each direction $d$, choose $g\in K$ with $\chi_d(g)=-1$.
By \eqref{eq:action}, $g$ exchanges the two $d$-rods and reverses
the longitude. Invariance of $\nu_i$ therefore gives
$\nu_i(\ell_{d,-})=-\nu_i(\ell_{d,+})$. This proves the second
matrix identity in \eqref{eq:nu}.

\Needspace{8\baselineskip}
\step{Injectivity on the boundary}
On $T_{i,\sigma}$ write $\ell=\ell_{i,\sigma}$ and $m=m_{i,\sigma}$.
Every element of its fundamental group has the form $\ell^a m^b$
with $a,b\in\Z$. The two periods recover both exponents, since
\[
             (\alpha_i,\nu_i)(\ell^a m^b)=(a,\sigma b).
\]
If this loop were null-homotopic in $N$, both periods would vanish.
Thus $a=b=0$, proving that the inclusion induces an injection on
fundamental groups.
\end{proof}

\subsection{The obstruction space}
In the next section the obstruction in coordinate $d$ will lie in
the part of $H^2(N)$ that transforms like $\alpha_d$. For a character
$\chi$ of $K$ write $H^q(N)_\chi=\{v:g^*v=\chi(g)v\text{ for all }g\in K\}$.
We describe a class in $H^2(N)$ by its six values on the boundary
tori. Write $e_{i,\sigma}$ for the corresponding coordinate vectors in $\R^6$.

\begin{lemma}\label{lem:cup}
Evaluation on the oriented boundary tori identifies
\begin{equation}\label{eq:hyperplane}
 H^2(N)\simeq\left\{w\in\R^6:\sum_{i,\sigma}w_{i,\sigma}=0\right\},
 \qquad H^2(N)_{\chi_d}=\R(e_{d,-}-e_{d,+}).
\end{equation}
Under this identification,
\begin{equation}\label{eq:cup}
 \nu_i\smile\alpha_d=\delta_{id}(e_{d,-}-e_{d,+}).
\end{equation}
\end{lemma}

\Needspace{7\baselineskip}
\begin{proof}
\step{The boundary classes}
The sum of the six oriented tori is the boundary of $N$, so their
classes add up to zero. To see why this is the only relation, use
the exact sequence of $(\T^3,N)$. By excision, we can keep just
the six solid tori and a thin collar around each one. Only the
collars remain in $N$. Retracting each collar onto the boundary
of its solid torus leaves six copies of the pair $(V,\partial V)$,
where $V=S^1\times D^2$. Each copy contributes one generator in
degree three, represented by $V$ itself, and one in degree two,
represented by a meridian disk $\{p\}\times D^2$.
The sequence becomes
\[
 H_3(\T^3)\xrightarrow{\Delta}\R^6\xrightarrow{\partial} H_2(N)
 \longrightarrow H_2(\T^3)\xrightarrow{\mathcal I}\R^6.
\]
The fundamental class of $\T^3$ gives $\Delta(1)=(1,\ldots,1)$.
The map $\partial$ sends the solid tori to their boundaries, each
oriented oppositely to the corresponding component of $\partial N$.

The map $\mathcal I$ records intersections with the rods. For example,
a generic torus $x=\mathrm{constant}$ meets both $X$-rods once
and misses the other four rods. In the cyclically oriented basis
of coordinate tori, with each meridian disk oriented by the normal
coordinates $(x_j,x_k)$ of its $i$-rod, we obtain
$\mathcal I(a,b,c)=(a,a,b,b,c,c)$.
Since $\mathcal I$ is injective, exactness makes $\partial$ surjective
with kernel spanned by $(1,\ldots,1)$. Dualizing gives the hyperplane
in \eqref{eq:hyperplane}.

\step{The action on each pair}
By \eqref{eq:action}, $K$ permutes the boundary tori and preserves
their boundary orientations. For each pair, take the sum and the
difference of the corresponding coordinate vectors,
\[
 u_i=e_{i,+}+e_{i,-},\qquad v_i=e_{i,-}-e_{i,+}.
\]
The sum is fixed. The difference changes sign exactly when the
rods are exchanged, so $g^*v_i=\chi_i(g)v_i$. Since the three
$\chi_i$ are distinct and nontrivial, we get
\[
 H^2(N)^K=\Big\{\sum_i a_i u_i:\sum_i a_i=0\Big\},\qquad
 H^2(N)_{\chi_i}=\R v_i .
\]

\step{The cup product}
On a torus, evaluating the cup product of two degree-one classes
amounts to taking the determinant of their periods in an oriented
basis. With columns ordered as $(\ell,m)$, Lemma~\ref{lem:period} gives
\[
 \langle\nu_i\smile\alpha_d,[T_{k,\sigma}]\rangle
   =\det\begin{pmatrix}\sigma Q_{ik}&\sigma\delta_{ik}\\
                      \delta_{dk}&0\end{pmatrix}
   =-\sigma\delta_{ik}\delta_{dk}.
\]
Only $i=k=d$ gives a nonzero value. In that case it is $-1$ on
$T_{d,+}$ and $+1$ on $T_{d,-}$, as asserted in \eqref{eq:cup}.
\end{proof}

\subsection{Choice of multipliers}
The \emph{multiplier} of $z\mapsto az+b$ is $a$. Before deformation
the holonomy of each loop in $N$ is a translation, so $a=1$.
In coordinate $d$ we use the periods of $\eta_d=\sum_i B_{di}\nu_i$
to prescribe the derivative of $\log a$ at $\eps=0$.
For the deformation in Section~\ref{sec:deform} we need
$\eta_d\smile\alpha_d=0$. By \eqref{eq:cup} this product equals
$B_{dd}(e_{d,-}-e_{d,+})$, so $B$ must have zero diagonal.

By \eqref{eq:nu}, $B$ records the meridian periods on the positive
rods. On the longitudes we get
$\eta_d(\ell_{i,+})=\sum_k B_{dk}Q_{ki}$, the $(d,i)$ entry of
$BQ$. Including the negative rods, we obtain
\begin{equation}\label{eq:ABperiod}
 \eta_d(\ell_{i,\sigma})=\sigma A_{di},\qquad
 \eta_d(m_{i,\sigma})=\sigma B_{di},\qquad A=BQ .
\end{equation}
Column $i$ of $A$ gives the three rates along $\ell_{i,+}$.
For the collars in Section~\ref{sec:inner}, we want axial expansion
and transverse contraction at equal rates, with the signs reversed
on $\ell_{i,-}$. Thus we set
\begin{equation}\label{eq:rates}
       A_{ii}=q_i,\qquad A_{di}=-q_i\quad(d\ne i),\qquad q_i>0 .
\end{equation}
To find $B$, observe that $2Q^2=I_3+Q$, so $Q^{-1}=2Q-I_3$.
Substituting \eqref{eq:rates} into $B=AQ^{-1}$ gives
\[
 \diag(B_{xx},B_{yy},B_{zz})
      =(q_x-q_y-q_z)\diag(-1,1,1).
\]
We therefore need $q_x=q_y+q_z$. Taking $(q_x,q_y,q_z)=(2,1,1)$ gives
\begin{equation}\label{eq:AB}
 B=\begin{pmatrix}0&-2&-2\\2&0&4\\2&4&0\end{pmatrix},\qquad
 A=\begin{pmatrix}2&-1&-1\\-2&1&-1\\-2&-1&1\end{pmatrix}.
\end{equation}

\section{An equivariant deformation}\label{sec:deform}

In coordinate $d$, a loop $\gamma$ in $N$ acts by
$z\mapsto z+\alpha_d(\gamma)$. We want to vary the multiplier
at the rate $\eta_d(\gamma)$ prescribed in \eqref{eq:ABperiod}.
The problem is to choose the translation parts so that the
affine maps still satisfy all the relations in $\pi_1(N)$.

We also need the half-turns to locate fixed points in
Section~\ref{sec:collar}. Each element of $K$ lifts to the
universal cover $\NN$ of $N$. Write $\GG$ for the group of all
such lifts and $\bar g\in K$ for the symmetry covered by $g\in\GG$.
The lifts of the identity are the deck transformations over $N$,
giving the exact sequence
\begin{equation}\label{eq:extension}
 1\longrightarrow\Gamma=\Deck(\NN/N)
  \longrightarrow\GG=\Deck(\NN/(N/K))
  \xrightarrow{\ g\mapsto\bar g\ }K\longrightarrow1.
\end{equation}
We identify $\Gamma$ with $\pi_1(N)$, acting on the left by
prefixing a loop to a path.

Lift the inclusion $N\subset\T^3$ to
$D_0=(\widetilde x_x,\widetilde x_y,\widetilde x_z):\NN\to\R^3$.
By \eqref{eq:turns}, $\bar g$ changes $x_d$ to
$\chi_d(\bar g)x_d$ plus a constant modulo one. Hence
$b_d(g)=\widetilde x_d(gv)-\chi_d(\bar g)\widetilde x_d(v)$
is constant in $v$, since it is continuous on the connected space
$\NN$ and its values differ by integers. Thus
\[
 h_{d,0}(g)(z)=\chi_d(\bar g)z+b_d(g),\qquad D_0(gv)=h_0(g)D_0(v),
\]
where $h_0$ is the product of the three coordinate representations.
For $g\in\Gamma$ we have $\bar g=1$ and $b_d(g)=\alpha_d(g)$,
the winding number in coordinate $d$.

\begin{proposition}\label{prop:deform}
For each $d$ there is a real analytic deformation
$h_{d,\eps}:\GG\to\Aff(\R)$ of $h_{d,0}$ for small $|\eps|$.
Its multipliers satisfy
\begin{align}
 \operatorname{sgn} h_{d,\eps}(g)'&=\chi_d(\bar g)
                                  &&(g\in\GG),\label{eq:sign}\\
 \log h_{d,\eps}(g)'&=\eps\eta_d(g)+t_d(\eps)\nu_d(g)
                                  &&(g\in\Gamma),\label{eq:tau}
\end{align}
where $t_d$ is real analytic and $t_d(0)=t_d'(0)=0$.
Here a prime on an affine map denotes its linear part.
\end{proposition}

For example, on $T_{d,+}$ the periods of $\eta_d$ on the longitude
and meridian are $q_d,0$, and those of $\nu_d$ are $0,1$ by
\eqref{eq:nu}. Thus the logarithms of the two multipliers are
$\eps q_d$ and $t_d(\eps)$. The correction $t_d$ leaves all
the prescribed first derivatives unchanged.

\begin{proof}
Fix $d$ and omit it from $\chi,\alpha,\eta,\nu$.

\step{Reducing to a two-dimensional complex}
We will assign an affine map to each edge and measure the error
in composing these maps around each triangle. In dimension two
every such assignment of errors is a $2$-cocycle.

Triangulate $N/K$ with its boundary a subcomplex. In the dual
graph, add an exterior vertex joined to the adjacent tetrahedron
across each boundary face. Choose a spanning tree rooted at this
vertex. In order of increasing distance from the root, collapse
each tetrahedron across the face pointing to its parent. This face
is free, since it lies on the boundary or its other tetrahedron
has already been removed.

Lifting these collapses gives two-dimensional deformation retracts
$X\subset N$ and $\widetilde X\subset\NN$ preserved by $K$ and $\GG$,
respectively. Thus $X$ is finite and $\widetilde X$ is simply connected.
Order the vertices of the quotient complex. Each lifted simplex
projects bijectively onto a simplex of the quotient, so it inherits
a vertex order. These orders agree on common faces and are
preserved by the group actions. Thus the usual simplicial cup
product with these orders commutes with pullback by the actions.

\step{The two paths across a triangle}
Write $C^q=C^q(X;\R)$ for the simplicial cochains and
$C^q_\chi$ for those satisfying $g^*c=\chi(g)c$ for all $g\in K$.
We use the same symbols for classes and their cocycle representatives.
On an edge $vw$ take $\alpha_{vw}$ to be the change in $\widetilde x_d$
along a lift of the edge. Changing the lift adds the same constant
at both endpoints, so $\alpha_{vw}$ is well defined. The formula
for $h_{d,0}$ gives $g^*\alpha=\chi(g)\alpha$.
For $\nu,\eta$ take invariant representatives by averaging over $K$.

Give each vertex its own real line. Starting at $\tau=0$ and
$c=\alpha$, let $\tau$ vary among invariant $1$-cocycles and
$c$ in $C^1_\chi$. For $v<w$ the map
$f_{vw}(z)=e^{\tau_{vw}}z+c_{vw}$ converts coordinates at $w$
to coordinates at $v$. In the reverse direction we use
$f_{vw}^{-1}(z)=e^{-\tau_{vw}}(z-c_{vw})$. Its translation part
is $-e^{-\tau_{vw}}c_{vw}$, whereas the ordinary cochain $c$
satisfies $c_{wv}=-c_{vw}$.

On a triangle $0<1<2$ we can pass from $2$ to $0$ either directly
or by way of $1$. The second route gives
\[
 (f_{01}\circ f_{12})(z)
      =e^{\tau_{01}+\tau_{12}}z+c_{01}+e^{\tau_{01}}c_{12}.
\]
Since $\delta\tau=0$, we have $\tau_{01}+\tau_{12}=\tau_{02}$,
so the multipliers agree. The difference of the translation parts
transforms by $\chi$, since $\tau$ is invariant and $c$ transforms
by $\chi$. At $\tau=0$ this error is $c_{01}+c_{12}-c_{02}=(\delta c)_{012}$.

\step{Why one extra parameter suffices}
At $\tau=0$, changing $c$ by $w\in C^1_\chi$ changes the errors
by $\delta w$. We can obtain every coboundary in $C^2_\chi$ this
way. Indeed, if $z=\delta w$ transforms by $\chi$ but $w$ does
not, average $w$ with the signs $\chi(g)$. This commutes with
$\delta$, so
\[
 \Pi_\chi=\tfrac14\sum_{g\in K}\chi(g)g^*,\qquad
 z=\delta w\in C^2_\chi\ \Longrightarrow\
 z=\Pi_\chi z=\delta(\Pi_\chi w).
\]
Thus $C^2_\chi\cap\delta C^1=\delta C^1_\chi$. Since $\dim X=2$,
all two-cochains are closed. Applying $\Pi_\chi$ to a representative
of a $\chi$-class preserves its class, so Lemma~\ref{lem:cup} gives
\begin{equation}\label{eq:split}
 C^2_\chi/\delta C^1_\chi\simeq H^2(N)_\chi
       =\R[\nu\smile\alpha],\qquad [\eta\smile\alpha]=0 .
\end{equation}
The last equality uses $B_{dd}=0$ in \eqref{eq:AB}.
Changing $c$ at $\tau=0$ misses just one direction, represented
by $\nu\smile\alpha$. We will obtain it by adding a multiple of
$\nu$ to $\tau$.

Choose a complement $P$ to $\ker(\delta|_{C^1_\chi})$ in $C^1_\chi$,
so each coboundary in $C^2_\chi$ is $\delta u$ for a unique
$u\in P$. For $(\eps,t,u)\in\R^2\times P$ put
\[
                 \tau=\eps\eta+t\nu,\qquad c=\alpha+u.
\]
We seek $t,u$ such that $\mathcal F=0$, where the error on each triangle is
\begin{equation}\label{eq:face}
 \mathcal F(\eps,t,u)_{012}=c_{01}+e^{\tau_{01}}c_{12}-c_{02}.
\end{equation}
For $g\in K$ the vertices $g0,g1,g2$ are still in order,
$g^*\tau=\tau$ and $g^*c=\chi(g)c$. Hence
\[
 \mathcal F_{g0,g1,g2}
    =\chi(g)\big(c_{01}+e^{\tau_{01}}c_{12}-c_{02}\big)
    =\chi(g)\mathcal F_{012}.
\]
Thus $\mathcal F$ takes values in $C^2_\chi$ for all parameters.

\step{Solving the triangle equations}
The map $\mathcal F$ is analytic and $\mathcal F(0,0,0)=\delta\alpha=0$.
At the origin the $t$-derivative of $e^{\tau_{01}}c_{12}$ is
$\nu_{01}\alpha_{12}=(\nu\smile\alpha)_{012}$. Including the
variation of $c$ gives
\[
 D_{(t,u)}\mathcal F(0,0,0):
 \R\oplus P\longrightarrow C^2_\chi,\qquad
             (s,w)\longmapsto s\,\nu\smile\alpha+\delta w .
\]
By the choice of $P$ and \eqref{eq:split},
\[
 \delta|_P:P\xrightarrow{\ \sim\ }\delta C^1_\chi,\qquad
 C^2_\chi=\R(\nu\smile\alpha)\oplus\delta P .
\]
Thus $s$ determines the cohomology class of the error and $w$
accounts for the remaining coboundary. The derivative is an
isomorphism, so the implicit function theorem gives analytic
$t(\eps),u(\eps)$ vanishing at zero and satisfying
$\mathcal F(\eps,t(\eps),u(\eps))=0$.

To see why $t$ has no linear term, differentiate this identity at zero. We obtain
\[
 0=\eta\smile\alpha+t'(0)\nu\smile\alpha+\delta u'(0).
\]
Passing to cohomology removes the last term. By \eqref{eq:split},
\[
   0=[\eta\smile\alpha]+t'(0)[\nu\smile\alpha]
       =t'(0)[\nu\smile\alpha],\qquad t'(0)=0 .
\]

\step{Adding the edge increments on the cover}
We now have $f_{01}\circ f_{12}=f_{02}$ on every triangle.
On $\widetilde X$ we want to express all the vertex coordinates
in a single real line. Write the change of coordinates at $v$ as
$H_v(z)=e^{\phi(v)}z+F(v)$. For a lifted edge $v<w$ we require
$H_w=H_v\circ\widetilde f_{vw}$. Comparing the two coefficients gives
\[
 \phi(w)-\phi(v)=\widetilde\tau_{vw},\qquad
 F(w)-F(v)=e^{\phi(v)}\widetilde c_{vw}.
\]
The first equation tells us how the scale changes along an edge.
The factor $e^{\phi(v)}$ in the second expresses the translation
at $v$ in the common coordinate.

Choose a vertex of $X$ as basepoint and let $v_*$ be the lift
represented by the constant path. Set $\phi(v_*)=0$ and sum
$\widetilde\tau$ along any edge path from $v_*$ to $v$ to obtain
$\phi(v)$. The sum is independent of the path since
$\delta\tau=0$ and $\widetilde X$ is simply connected.

For each edge $v<w$ define the increments of $F$ by
\[
             b_{vw}=e^{\phi(v)}\widetilde c_{vw},\qquad
             b_{wv}=-b_{vw}.
\]
The reverse increment agrees with the inverse affine map, since
$e^{\phi(w)}(-e^{-\widetilde\tau_{vw}}\widetilde c_{vw})
=-e^{\phi(v)}\widetilde c_{vw}=-b_{vw}$.
The increments sum to zero around each triangle. Indeed, by
\eqref{eq:face}, suppressing tildes on the lifted triangle,
\[
   (\delta b)_{012}
       =e^{\phi(0)}(c_{01}+e^{\tau_{01}}c_{12}-c_{02})=0 .
\]
We can therefore sum $b$ along paths to obtain the unique vertex
function $F$ with $\delta F=b$ and $F(v_*)=\widetilde x_d(v_*)$.

\step{Recovering the representation}
For $g\in\GG$ we seek a single affine map taking $F(v)$ to $F(gv)$
for every vertex $v$. Since $\tau$ is invariant, the increments
of $\phi$ on an edge and its $g$-translate agree. Thus
$T(g)=\phi(gv)-\phi(v)$ is independent of $v$.
For $g\in\Gamma$, a path from $v_*$ to $gv_*$ projects to a loop
representing $g$, so $T(g)=\langle[\tau],[g]\rangle$.

The scale changes by $e^{T(g)}$, and $c$ picks up the sign
$\chi(\bar g)$. Put $\lambda(g)=\chi(\bar g)e^{T(g)}$.
Since $gv<gw$ whenever $v<w$ on an edge,
\begin{align*}
 b_{gv,gw}&=e^{\phi(v)+T(g)}\chi(\bar g)\widetilde c_{vw}
             =\lambda(g)b_{vw},\\
 \delta(F\circ g-\lambda(g)F)&=0,\qquad
 \beta(g)=F(gv)-\lambda(g)F(v).
\end{align*}
Thus $\beta(g)$ is also independent of $v$. Computing $T(gh)$
by inserting $\phi(hv)$ gives $T(gh)=T(g)+T(h)$. Likewise,
substituting $F(hv)=\lambda(h)F(v)+\beta(h)$ into the formula
for $F(ghv)$ gives the affine composition laws
\[
 \lambda(gh)=\lambda(g)\lambda(h),\qquad
 \beta(gh)=\beta(g)+\lambda(g)\beta(h).
\]
Hence $h_{d,\eps}(g)(z)=\lambda(g)z+\beta(g)$ is a representation.
Its multiplier has sign $\chi(\bar g)$, and for $g\in\Gamma$ its
logarithm is $T(g)=\eps\eta(g)+t(\eps)\nu(g)$. This proves
\eqref{eq:sign} and \eqref{eq:tau} with $t_d=t$.

For each vertex the sums defining $\phi$ and $F$ are finite,
so the coefficients are analytic in $\eps$. At $\eps=0$ we have
$\phi=0$ and $b=\widetilde\alpha$. Thus $F$ and $\widetilde x_d$
agree at $v_*$ and have the same edge increments. They agree on
all vertices, so we recover $h_{d,0}$.
\end{proof}

\begin{remark}\label{rem:cubic}
The gluing uses only $t_i(\eps)=O(\eps^2)$. In fact
$t_i(\eps)=O(\eps^3)$. The reason is that the first derivatives
of the translations along the two $i$-meridians are opposite
by homology and equal by symmetry.

Write $h_{i,\eps}(\gamma)(z)=a_\gamma z+b_\gamma$ and
$m_\pm=m_{i,\pm}$. The coordinate torus $\{x_i=1/8\}$ misses the
four transverse tubes, since their axes have $x_i\in\tfrac14\Z/\Z$
and $r_0<1/24$. It cuts each of the two $i$-tubes in a disk.
Thus $S=N\cap\{x_i=1/8\}$ is a torus with two open disks removed.
Base both meridians at a common point of $S$ using paths in $S$,
and join this point to the basepoint of $N$ by a single path.
We evaluate $h_{i,\eps}$ on loops in $S$ via the resulting
homomorphism $\pi_1(S)\to\Gamma$.

Every loop $\gamma$ in $S$ has $\alpha_i(\gamma)=0$, since $x_i$
is constant there. Hence $a_\gamma(0)=1$ and $b_\gamma(0)=0$.
Differentiating $b_{\gamma\delta}=b_\gamma+a_\gamma b_\delta$
shows that $v_\gamma=\left.\frac{\diff}{\diff\eps}\right|_0 b_\gamma$
is additive on $\pi_1(S)$. The boundary relation
$[m_+]+[m_-]=0$ in $H_1(S)$ therefore gives $v_{m_+}+v_{m_-}=0$.

For $j\ne i$, the symmetry $s_j$ exchanges the tubes and reverses
their meridians. Although $s_j$ moves the slice $S$, it takes the unbased
meridian on $T_{i,+}$ to a loop freely homotopic on $T_{i,-}$
to the inverse meridian. Thus for a lift $g_0$ of $s_j$ the
based loops satisfy
$g_0m_+g_0^{-1}=k m_-^{-1}k^{-1}$ for some
$k\in\Gamma$. Taking $g=k^{-1}g_0$ gives $gm_+g^{-1}=m_-^{-1}$.
By \eqref{eq:nu}, \eqref{eq:ABperiod} and \eqref{eq:tau},
$a_{m_\pm}=e^{\pm t_i(\eps)}=1+O(\eps^2)$.
Comparing translation parts and differentiating at zero gives
\[
 -a_{m_-}^{-1}b_{m_-}=a_g b_{m_+}+(1-a_{m_+})b_g
 \quad\Longrightarrow\quad -v_{m_-}=-v_{m_+}.
\]
The minus sign on the left comes from inverting $m_-$, and the
one on the right from $a_g(0)=\chi_i(s_j)=-1$. The term
$(1-a_{m_+})b_g$ is $O(\eps^2)$. Thus $v_{m_+}=v_{m_-}$.
Their sum is zero, so both vanish and $b_{m_+}=O(\eps^2)$.

Finally, base $\ell=\ell_{i,+}$ by the same path as $m_+$.
We have $a_\ell=e^{\eps q_i}$ since $Q_{ii}=0$, and
$b_\ell(0)=\alpha_i(\ell)=1$. Comparing translation parts in
$\ell m_+=m_+\ell$ gives
\[
 (e^{t_i(\eps)}-1)b_\ell=(e^{\eps q_i}-1)b_{m_+}=O(\eps^3),
 \qquad b_\ell=1+O(\eps).
\]
Dividing by $b_\ell$ gives $e^{t_i(\eps)}=1+O(\eps^3)$.
Taking logarithms yields $t_i(\eps)=O(\eps^3)$, or equivalently
$t_i''(0)=0$.
\end{remark}

\section{The affine structure on the double}\label{sec:collar}

For small $\eps>0$ put $h_\eps=(h_{x,\eps},h_{y,\eps},h_{z,\eps})$
as in Proposition~\ref{prop:deform}. Under $D_0$ each lifted boundary
torus maps to a cylinder. We will construct new coordinates in
which its image lies in a plane. Reflection in the plane then
extends the coordinates across the seam of the double. We use
$\GG$ to find the plane and only $\Gamma$ to construct charts on $N$.

\subsection{A lift of the half-turn}
For each boundary torus fix one component of the preimage of its
collar in $\NN$. Write $U$ for the one over $T_{i,\sigma}$.
Since the torus is $\pi_1$-injective by Lemma~\ref{lem:period},
$U$ is the universal cover of the collar. Both $u$ and $\theta$
therefore lift to real coordinates. In cyclic order, with
$(C,S)=(\cos 2\pi\theta,\sin 2\pi\theta)$, choose lifts in
\eqref{eq:cylinder} so that
\begin{equation}\label{eq:D0}
 D_0(u,r,\theta)=(c_i+u,c_j+rC,c_k+rS),\qquad u,\theta\in\R .
\end{equation}
The choice of $U$ lets us regard the longitude and meridian
as specific deck transformations in $\Gamma$. On $U$ the
longitude $\ell=\ell_{i,\sigma}$ adds one to $u$, and the
meridian $m=m_{i,\sigma}$ adds one to $\theta$. They generate
the stabilizer of $U$ in $\Gamma$. Replacing $U$ by $gU$
conjugates both elements by $g$.

By \eqref{eq:half}, $s_i$ adds half a turn to each circle
coordinate. Prescribe this shift at one point of $U$ to choose
a lift $S_i\in\GG$. By uniqueness of lifts it acts throughout $U$ by
\begin{equation}\label{eq:lift}
 S_i(u,r,\theta)=(u+\tfrac12,r,\theta+\tfrac12),\qquad
 S_i^2=\ell m,\qquad [S_i,\ell]=[S_i,m]=1 .
\end{equation}
The shift commutes with both translations and its square adds one
to both coordinates. The identities hold on all of $\NN$ since a
deck transformation is determined by its value at one point.

For $d=i,j,k$ write $L_d=\log h_{d,\eps}(\ell)'$ and
$M_d=\log h_{d,\eps}(m)'$. By \eqref{eq:nu}, \eqref{eq:ABperiod}
and \eqref{eq:tau}, the logarithms of the multipliers are
\begin{equation}\label{eq:logs}
\begin{aligned}
 L_d&=\sigma(\eps A_{di}+t_d(\eps)Q_{di}),&
 M_d&=\sigma(\eps B_{di}+t_d(\eps)\delta_{di}),\\
 L_i&=\sigma\eps q_i,& M_i&=O(\eps^2),\\
 L_j/L_i&=-1+O(\eps),& L_k/L_i&=-1+O(\eps).
\end{aligned}
\end{equation}
Here $Q_{ii}=B_{ii}=0$ and $t_d(\eps)=O(\eps^2)$. The two ratios
tend to $-1$ because $A_{ji}=A_{ki}=-A_{ii}$ by \eqref{eq:rates}.

Since each $e^{L_d}\ne1$, the map $h_\eps(\ell)$ has a unique fixed
point $p=(p_i,p_j,p_k)$ for this choice of $U$. Both $h_\eps(m)$
and $h_\eps(S_i)$ commute with $h_\eps(\ell)$. They therefore
send $p$ to a fixed point of $h_\eps(\ell)$, hence to $p$ itself.

\begin{lemma}\label{lem:centers}
Writing $P=c_i-p_i$, we have
\[
 PL_i=1+O(\eps),\qquad PM_i=O(\eps),\qquad
 p_j=c_j+O(\eps),\qquad p_k=c_k+O(\eps).
\]
\end{lemma}

\begin{proof}
If $f(z)=p_d+\mu(z-p_d)$, then $f(c_d)-c_d=(\mu-1)(c_d-p_d)$.
In the axial direction take $f=h_{i,\eps}(\ell)$. At $\eps=0$
the longitude translates by one, so $f(c_i)-c_i=1+O(\eps)$.
Since $\mu=e^{L_i}$, we get
\[
 PL_i=\frac{L_i}{e^{L_i}-1}\big(h_{i,\eps}(\ell)(c_i)-c_i\big)
          =1+O(\eps),\qquad PM_i=(PL_i)M_i/L_i=O(\eps).
\]
For $d=j,k$ the longitude tends to the identity, so both the
displacement and $\mu-1$ tend to zero. The half-turn fixes the
same $p$ and its multiplier tends to $-1$. Indeed, adding $1/2$
to $\theta$ reverses $C,S$, so \eqref{eq:D0} and \eqref{eq:lift} give
\[
 h_{d,0}(S_i)(z)=2c_d-z,\qquad
 p_d-c_d=\frac{h_{d,\eps}(S_i)(c_d)-c_d}{1-h_{d,\eps}(S_i)'}
           =\frac{O(\eps)}{2+O(\eps)}.\qedhere
\]
\end{proof}

\subsection{From a cylinder to a plane}\label{sec:inner}
In coordinate $d$ the longitude and meridian multiply the
displacement from $p_d$ by $e^{L_d}$ and $e^{M_d}$, respectively.
The factor $\exp(L_du+M_d\theta)$ gives exactly these multipliers.
We can still choose the dependence on $r$ and include factors
of period one in $\theta$.

At $r=r_0$ we want the axial displacement to vanish, so that
the boundary lies in $x_i=p_i$. At the outer end we want to
recover the cylinder in \eqref{eq:D0} as $\eps\to0$. To interpolate,
we use two functions $a,b$ of $r$.

On $r_0\le r\le3r_0$ put $t=(r-r_0)/r_0$.
Choose a smooth nonincreasing function $\lambda(t)$ equal to one
near $0$ and zero for $t$ near and above $1$. Define
\begin{equation}\label{eq:profiles}
 a=1-(1-t)\lambda,\qquad b=r_0\big(1+t(1-\lambda)\big).
\end{equation}
Thus $(a,b)=(t,r_0)$ near the inner end and $(a,b)=(1,r)$
for $r\ge 2r_0$. At $u=\theta=0$ we take the axial displacement
to be $Pa$ and the transverse radius to be $b$. In general set
\begin{equation}\label{eq:plane}
 \begin{aligned}
 E_d&=\exp(L_du+M_d\theta),\\
 H_\eps(u,r,\theta)&=
        (p_i+PaE_i,\ p_j+bCE_j,\ p_k+bSE_k).
 \end{aligned}
\end{equation}
Adding one to $u$ multiplies $E_d$ by $e^{L_d}$. Adding one to
$\theta$ multiplies $E_d$ by $e^{M_d}$ and leaves $C,S$ unchanged.
This proves the two equivariance identities
\[
 H_\eps\circ\ell=h_\eps(\ell)H_\eps,\qquad
 H_\eps\circ m=h_\eps(m)H_\eps .
\]

At $r=r_0$ the axial coordinate is constant. How can the map
still have full rank? Varying $r$ moves the image normally to the
plane. Increasing $u$ by $s$ scales the two displacements from
$(p_j,p_k)$ by $e^{sL_j}$ and $e^{sL_k}$, respectively.
Figure~\ref{fig:collar} shows these motions at $u=\theta=0$.
Varying $\theta$ changes both the direction $(C,S)$ and the
factors $E_j,E_k$. The next calculation shows that the three
derivatives remain independent throughout the collar.

\begin{lemma}\label{lem:jac}
In coordinates $(u,r,\theta)$, uniformly on the lifted collar,
\begin{equation}\label{eq:jac}
      \frac{\det\diff H_\eps}{E_iE_jE_k}
             =2\pi b(ab)' + O(\eps),\qquad (ab)'\ge\tfrac34 ,
\end{equation}
where the prime denotes $\diff/\diff r$. In particular $H_\eps$
has full rank up to the boundary.
\end{lemma}

\begin{proof}
\step{Removing the scale factors}
Since $u,\theta$ are unbounded on $U$, $E_d$ need not be close
to one. Divide row $d$ of $\diff H_\eps$ by $E_d>0$ to obtain
the determinant on the left of \eqref{eq:jac}. In the first row
$(PaL_i,Pa',PaM_i)$ the entry $Pa'$ can be large because
$P$ is of order $\eps^{-1}$. Multiply this row by $L_i$ and
divide the first column by $L_i$. This preserves the determinant
and replaces $Pa'$ by $(PL_i)a'$. By Lemma~\ref{lem:centers}
and \eqref{eq:logs}, the resulting matrix is
\[
\begin{aligned}
 &\begin{pmatrix}
   PL_i a & PL_i a' & PL_i aM_i\\
   bC L_j/L_i & b'C & b(M_jC-2\pi S)\\
   bS L_k/L_i & b'S & b(M_kS+2\pi C)
 \end{pmatrix}\\
 &\hspace{24mm}=
 \begin{pmatrix}
      a & a' & 0\\
      -bC & b'C & -2\pi bS\\
      -bS & b'S &  2\pi bC
 \end{pmatrix}+O(\eps).
\end{aligned}
\]
The error is uniform. The entries are independent of $u$ and
periodic in $\theta$, and $r$ ranges over a fixed compact interval.

\step{Radial and angular directions}
Rotate the last two rows $R_j,R_k$ of the leading matrix to
$CR_j+SR_k$ and $-SR_j+CR_k$. These are the radial and
angular components. The determinant is unchanged, giving
\[
 \det\begin{pmatrix}a&a'&0\\-b&b'&0\\0&0&2\pi b\end{pmatrix}
          =2\pi b(ab)' .
\]
The entry $-b$ comes from the limits $L_j/L_i,L_k/L_i\to-1$
in \eqref{eq:logs}. This minus sign makes the terms in
$(ab)'=ab'+a'b$ add. Near the outer end only $ab'$ contributes,
and near the inner end only $a'b$ does.

\step{A lower bound}
Since $b\ge r_0$, a positive lower bound for $(ab)'$ suffices.
Write $\dot\lambda=\diff\lambda/\diff t$. Differentiating
\eqref{eq:profiles} gives
\[
 r_0a'=\lambda-(1-t)\dot\lambda\ge\lambda,\qquad
 b'=1-\lambda-t\dot\lambda\ge1-\lambda ,
\]
since $\lambda$ decreases only for $0<t<1$. Also $b\ge r_0$
and $a\ge1-\lambda$. Hence $a'b\ge\lambda$ and
$ab'\ge(1-\lambda)^2$, so
\[
             (ab)'\ge\lambda+(1-\lambda)^2
                      =(\lambda-\tfrac12)^2+\tfrac34.\qedhere
\]
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=4.15cm,y=1.78cm,line cap=round,line join=round,
  color=pblack,every node/.style={font=\small,inner sep=1.5pt}]
  \draw[edgeink,tip] (-1.28,0)--(1.33,0) node[right] {$X$};
  \draw[edgeink,tip] (0,-.09)--(0,2.28) node[above] {$Y$};
  \draw[guide] (-1,0)--(-1,1.50) (1,0)--(1,1.50);
  \draw[guide] (-1,2)--(1,2);
  \draw[object] (0,1)--(.28,1) .. controls (.87,1) and (1,1.23) .. (1,1.74)--(1,2);
  \draw[marked] (0,1)--(-.28,1) .. controls (-.87,1) and (-1,1.23) .. (-1,1.74)--(-1,2);
  \node[dotmark] at (0,1) {};
  \node[above right] at (0,1.03) {$(0,1)$};
  \node[above] at (1,2.04) {$(1,2)$};
  \node[above] at (-1,2.04) {$(-1,2)$};
  \node[below] at (1,0) {$1$};
  \node[below] at (-1,0) {$-1$};
  \node[above] at (.52,1.36) {$H_\eps$};
  \node[above] at (-.52,1.36) {$J_i H_\eps$};
  \foreach \d in {-1,1}{
    \draw[edgeink,tip] (\d*.25,1)--(\d*.34,.64);
    \draw[edgeink,tip] (\d,1.8)--(\d*1.17,1.494);
  }
\end{tikzpicture}
\caption{The collar and its reflection at $u=\theta=0$,
$r_0\le r\le 2r_0$. In coordinates $X=(x_i-p_i)/P$,
$Y=(x_j-p_j)/r_0$ the curves show $(\pm a,b/r_0)$ schematically.
The arrows indicate $L_i^{-1}\partial_u(X,Y)=(X,(L_j/L_i)Y)\to(X,-Y)$.
At the seam the vertical limit is normal to the profile.}
\label{fig:collar}
\end{figure}

\FloatBarrier
\subsection{Extending the collar maps}\label{sec:imm}
We first construct a $\Gamma$-equivariant immersion on $\NN$.
To join it to $H_\eps$ we will show that on a compact fundamental
domain in the overlap, both maps are close to $D_0$ in $C^1$.

\step{Averaging}
Choose a compact set $K_0\subset\NN$ projecting onto $N$.
For example, cover $N$ by finitely many open sets whose closures
lie in evenly covered neighborhoods, and lift each closure once.
Choose a nonnegative smooth function of compact support on $\NN$
that is positive on $K_0$. Its translates have a positive, locally
finite sum because the deck action is properly discontinuous.
Dividing the function by this sum gives $\rho$ with
$\sum_{g\in\Gamma}\rho(g^{-1}v)=1$. We use these weights to average
the maps $v\mapsto h_\eps(g)D_0(g^{-1}v)$, setting
\begin{equation}\label{eq:average}
 D_\eps(v)=\sum_{g\in\Gamma}\rho(g^{-1}v)\,
                               h_\eps(g)D_0(g^{-1}v).
\end{equation}
In $D_\eps(\gamma v)$ put $g=\gamma k$. The weights become
$\rho(k^{-1}v)$ and $h_\eps(g)=h_\eps(\gamma)h_\eps(k)$.
Since the weights sum to one, the affine map $h_\eps(\gamma)$
can be taken outside the sum. Thus $D_\eps(\gamma v)=h_\eps(\gamma)D_\eps(v)$.

At $\eps=0$ every map being averaged equals $D_0$. The sums
are finite on compact sets, so $D_\eps\to D_0$ in $C^1$ there.
Since $D_0$ has full rank on $K_0$, so does $D_\eps$ for all
sufficiently small $\eps$. Equivariance gives full rank everywhere.

\step{Comparing the two maps}
On $2r_0\le r\le3r_0$ we have $(a,b)=(1,r)$. The longitude
and meridian shift $u$ and $\theta$ by integers, so we work on
\[
 B=\{2r_0\le r\le3r_0,\ 0\le u,\theta\le1\}.
\]
Here $E_d=1+O(\eps)$ in $C^1(B)$. The large terms $p_i$ and $P$
cancel in $p_i+PE_i=c_i+P(E_i-1)$. Expanding $E_i$ and using
$P=O(\eps^{-1})$ and Lemma~\ref{lem:centers} gives
\begin{align*}
 p_i+PE_i&=c_i+P(L_i u+M_i\theta)+O(|P|\eps^2)
                 =c_i+u+O(\eps),\\
 (\partial_u,\partial_r,\partial_\theta)(p_i+PE_i)
          &=(PL_i E_i,0,PM_i E_i)=(1,0,0)+O(\eps).
\end{align*}
For $d=j,k$ we have $p_d-c_d=O(\eps)$, so the transverse
coordinates converge in $C^1(B)$ to $c_j+rC$ and $c_k+rS$.
Together these estimates give $H_\eps\to D_0$ in $C^1(B)$.

\step{Joining the maps}
Choose a fixed smooth cutoff $\xi(r)$ equal to one for $r\le2r_0$
and zero near $3r_0$. On $U$ put
$\widehat D_\eps=(1-\xi)D_\eps+\xi H_\eps$. Differentiating the
cutoff introduces one more term, which tends to zero because
$\diff\xi$ is bounded and $H_\eps-D_\eps\to0$ on $B$. Thus
\[
 \diff\widehat D_\eps=(1-\xi)\diff D_\eps+\xi\,\diff H_\eps
                 +(H_\eps-D_\eps)\otimes\diff\xi
             \longrightarrow\diff D_0
\]
uniformly on $B$. Hence $\widehat D_\eps$ has full rank there.
Both maps are $\langle\ell,m\rangle$-equivariant, and the
cutoff depends only on $r$. Their affine combination is therefore
equivariant, so full rank on $B$ gives full rank throughout the
overlap. For $r\le2r_0$ we have $\widehat D_\eps=H_\eps$,
and Lemma~\ref{lem:jac} applies.

Extend to $gU$ by $\widehat D_\eps(gv)=h_\eps(g)\widehat D_\eps(v)$
for $v\in U$. Two choices of $g$ differ on the right by an element
of the stabilizer $\langle\ell,m\rangle$, so this is well defined.
Near $3r_0$ we have $\xi=0$, so this extension agrees with
$D_\eps$ there. The six collars in $N$ are disjoint, and we can
choose $\eps>0$ small enough for all six estimates at once.
Using $D_\eps$ elsewhere gives a smooth $\Gamma$-equivariant
immersion $\widehat D_\eps$ on $\NN$.

\subsection{Reflection across the boundary}\label{sec:reflection}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
On each copy of $N$ lift a small open set in the interior to
$\NN$. Since $\widehat D_\eps$ has full rank, it gives a chart
after shrinking the open set if necessary. Changing the lift
by $g\in\Gamma$ changes the chart by $h_\eps(g)$.

\step{A chart across the seam}
Reflect in the plane $x_i=p_i$ containing the boundary image of
$U$. Write $J_i$ for this reflection, keeping the choice of
$U$ implicit. Since the longitude and meridian act diagonally
about $p$, $J_i$ commutes with both,
\[
 J_i(x_i,x_j,x_k)=(2p_i-x_i,x_j,x_k),\qquad
 J_i h_\eps(\gamma)=h_\eps(\gamma)J_i
          \quad(\gamma\in\langle\ell,m\rangle).
\]
Use the same local lift of $(u,\theta)$ on both copies. Let $s$
be the signed distance from the seam, with $s=r-r_0$ on $N$ and
$s=r_0-r$ on $-N$. Near $s=0$ the profiles in \eqref{eq:profiles}
are $a=|s|/r_0$ and $b=r_0$. Using $H_\eps$ on both copies would
give the same image at $s$ and $-s$. Reflecting the second copy
replaces $|s|$ by $s$ in the axial displacement, giving
\begin{equation}\label{eq:seam}
 \begin{cases}
  H_\eps &\text{on }N,\\
  J_iH_\eps &\text{on }-N
 \end{cases}
 \quad=\quad
 \big(p_i+P(s/r_0)E_i,\ p_j+r_0 CE_j,\ p_k+r_0 SE_k\big).
\end{equation}
This formula is smooth in $s$. Since $P\ne0$ and $E_i>0$,
the parts of this chart with $s>0$ and $s<0$ lie on opposite
sides of the plane, as in Figure~\ref{fig:collar}.
At $s=0$ the differential agrees with
that of $H_\eps$ on the first side. Lemma~\ref{lem:jac} gives full
rank, so \eqref{eq:seam} is a local chart across the seam.

\step{Changing the lift}
When $U$ is replaced by $gU$, the plane moves by $h_\eps(g)$.
Transport its reflection $J_U=J_i$ by the same map,
\[
 J_{gU}=h_\eps(g)J_Uh_\eps(g)^{-1},\qquad g\in\Gamma .
\]
If $g_1U=g_2U$, then $g_2^{-1}g_1\in\langle\ell,m\rangle$.
Thus $h_\eps(g_2^{-1}g_1)$ commutes with $J_U$, so
$J_{g_1U}=J_{g_2U}$. Using the same change of lift on both
copies gives
\[
 \begin{aligned}
        \widehat D_\eps(gv)&=h_\eps(g)\widehat D_\eps(v)
                    &&\text{on }N,\\
 J_{gU}\widehat D_\eps(gv)&=h_\eps(g)J_U\widehat D_\eps(v)
                    &&\text{on }-N.
 \end{aligned}
\]
Thus the change of coordinates between two seam charts is locally
the same affine map $h_\eps(g)$ on both sides. Transitions to
interior charts are compositions of elements of $h_\eps(\Gamma)$
and reflections. All have diagonal linear parts in the fixed order
$x,y,z$. By Lemma~\ref{lem:jac} the immersion $\widehat D_\eps$
preserves orientation near the boundary, hence on the connected
space $\NN$. The seam charts agree with this orientation on the
first copy. Postcomposing the interior charts of $-N$ with one
fixed coordinate reflection makes the entire atlas oriented and
keeps all linear parts diagonal. This constructs the required
affine structure on $M$. Proposition~\ref{prop:top} proves the
remaining assertions.
\end{proof}

\FloatBarrier

\section{The holonomy and the developing image}\label{sec:hol}

Use a restriction of $\widehat D_\eps$ on the first copy as the
initial chart and write
\[
 h:\pi_1(M)\longrightarrow\Aff(\R^3),\qquad
 G=h(\pi_1(M)),\qquad
 \Lambda=\{w\in\R^3:T_w\in h_\eps(\Gamma)\}.
\]
Folding $M$ onto its first copy of $N$ gives a retraction, so
$\Gamma=\pi_1(N)$ embeds in $\pi_1(M)$. Choose a basepoint in
the initial chart and compatible lifts to $\NN$ and $\widetilde M$.
A loop in $N$ can be moved into the interior. Along its lift,
continuation of the initial chart is given by $\widehat D_\eps$.
Thus for $\gamma\in\Gamma$ and $v$ near the initial lift,
$h(\gamma)\widehat D_\eps(v)=\widehat D_\eps(\gamma v)
=h_\eps(\gamma)\widehat D_\eps(v)$. Two affine maps agreeing on
an open set coincide, so $h|_\Gamma=h_\eps|_\Gamma$.

\begin{lemma}\label{lem:dense}
For all sufficiently small $\eps>0$ the subgroup $\Lambda$ is dense
in $\R^3$.
\end{lemma}

\begin{proof}
We will find three linearly independent vectors in $\Lambda$
of arbitrarily small length. Their integer combinations will
then approximate any vector in $\R^3$.

\step{A translation with three nonzero components}
Write $a_i=h_\eps(\ell_{i,+})$ using the collar lifts chosen in
Section~\ref{sec:collar}. Since the linear parts are diagonal,
$a_xa_y$ and $a_ya_x$ have the same linear part and differ by
a translation. To compute it, fix a coordinate $d$. In this calculation
write $a_x,a_y$ for the two maps in coordinate $d$ and $p,q$
for their respective fixed points,
\[
 a_x(t)=p+\lambda(t-p),\qquad a_y(t)=q+\mu(t-q).
\]
The constant terms of $a_xa_y$ and $a_ya_x$ in this coordinate
are respectively
\[
 (1-\lambda)p+\lambda(1-\mu)q,\qquad
 (1-\mu)q+\mu(1-\lambda)p .
\]
Since $[a,b]=aba^{-1}b^{-1}=(ab)(ba)^{-1}$, the difference of
these constant terms is the $d$-th component of the translation
vector. Thus
\begin{equation}\label{eq:comm}
 [a_x,a_y]=T_w,\qquad w_d=(1-\lambda)(1-\mu)(p-q)
\end{equation}
with $w\in\Lambda$. Neither multiplier equals one by
\eqref{eq:logs}. To compare $p$ and $q$, recall that
$PL_i\to1$ and $L_i\to0$ by Lemma~\ref{lem:centers} and
\eqref{eq:logs}. Thus the axial coordinate diverges in absolute
value while the transverse coordinates tend to those of the rod.
For the two rods $X_+$ and $Y_+$ this gives
\[
 \begin{array}{c|ccc}
       d&x&y&z\\ \hline
  p & |p|\to\infty&O(1)&p\to 0\bmod\Z\\
  q & O(1)&|q|\to\infty&q\to 1/4\bmod\Z
 \end{array}
\]
In each of the first two columns only one entry tends to
infinity in absolute value. In the third column the limits
differ even modulo one by \eqref{eq:link}. Thus $w_xw_yw_z\ne0$.

\step{Choosing the contraction}
To make the iterates of $w$ span $\R^3$ as they shrink,
we want to contract the three coordinates at different rates.
Consider $a_x^{n_x}a_y^{n_y}a_z^{n_z}$ and put $r_i=q_i n_i$.
By \eqref{eq:rates}, the $i$-th factor contributes $r_i$ to the
first derivative of the logarithmic multiplier in its own
coordinate and $-r_i$ in the other two. In coordinate $d$ the
sum is $2r_d-(r_x+r_y+r_z)$.

To make all three sums negative and distinct, choose distinct
$r_i$ with each less than the sum of the other two. For instance,
$(r_x,r_y,r_z)=(2,3,4)$ works. Since $(q_x,q_y,q_z)=(2,1,1)$,
we take $(n_x,n_y,n_z)=(1,3,4)$.

Let $g=a_xa_y^3a_z^4$ and write its linear part as
$D=\diag(\lambda_x,\lambda_y,\lambda_z)$. By
\eqref{eq:AB} and \eqref{eq:logs},
\[
 \begin{pmatrix}\log\lambda_x\\\log\lambda_y\\\log\lambda_z\end{pmatrix}
 =\eps A\begin{pmatrix}1\\3\\4\end{pmatrix}+O(\eps^2)
 =\eps\begin{pmatrix}-5\\-3\\-1\end{pmatrix}+O(\eps^2).
\]
For every sufficiently small $\eps>0$ we thus have
$0<\lambda_x<\lambda_y<\lambda_z<1$ and $w_xw_yw_z\ne0$.
Fix such an $\eps$ for the rest of the proof.

\step{Approximating an arbitrary vector}
Since $g(x+v)=g(x)+Dv$, we have $gT_vg^{-1}=T_{Dv}$.
Conjugating by $g$ and $g^{-1}$ in $h_\eps(\Gamma)$ thus
preserves the translation subgroup. In particular $w,Dw,D^2w$
belong to $\Lambda$. Row $d$ of the matrix with these columns is
$w_d(1,\lambda_d,\lambda_d^2)$. Factoring out the $w_d$ leaves
a Vandermonde determinant, so
\[
 D\Lambda=\Lambda,\qquad
 \det[w,Dw,D^2w]=w_xw_yw_z
   (\lambda_y-\lambda_x)(\lambda_z-\lambda_x)(\lambda_z-\lambda_y)
       \ne0.
\]
Thus $w,Dw,D^2w$ form a basis of $\R^3$. For each $n\ge0$
we apply the invertible map $D^n$ to this basis. The resulting
vectors $D^nw,D^{n+1}w,D^{n+2}w$ still form a basis and belong
to $\Lambda$. All three tend to zero as $n\to\infty$.

Given $v\in\R^3$, write $v=\sum_{j=0}^2 b_jD^{n+j}w$ in this
basis. Round each $b_j$ to a nearest integer $m_j$. The vector
$\sum_{j=0}^2 m_jD^{n+j}w$ belongs to $\Lambda$ because $\Lambda$
is an additive subgroup. Since $|b_j-m_j|\le1/2$, the triangle
inequality gives
\[
 \operatorname{dist}(v,\Lambda)
     \le\tfrac12\sum_{j=0}^2 |D^{n+j}w|
        \longrightarrow 0.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onto}]
\step{The developing image}
Since $\Lambda\subseteq G\cap\R^3$, Lemma~\ref{lem:dense} gives
density of the translation subgroup. The image
$\Omega=\dev(\widetilde M)$ is open because $\dev$ is a local
diffeomorphism. Choose an open ball $B\subset\Omega$. By
equivariance, translating by any $w\in\Lambda$ preserves $\Omega$.

To see why the translates of $B$ cover $\R^3$, fix $y\in\R^3$.
The open ball $y-B=\{y-b:b\in B\}$ meets $\Lambda$ by density.
For $w$ in this intersection we have $y-w\in B$, so $y\in B+w$.
Thus
\[
              \R^3=B+\Lambda\subseteq\Omega+\Lambda=\Omega .
\]

\step{The kernel}
The diagonal linear parts commute, so each commutator in $G$
is a translation. Thus $[G,G]$ is abelian, as is the quotient
$G/[G,G]$. This makes $G$ metabelian.
It is amenable because abelian groups are amenable and amenability
is preserved under extensions.

If $\ker h$ were amenable, applying the same extension property to
\[
        1\longrightarrow\ker h\longrightarrow\pi_1(M)
                      \longrightarrow G\longrightarrow1
\]
would make $\pi_1(M)$ amenable as well. This would give $\|M\|=0$
by \cite[\S3.1, p.~40]{Gro}, contrary to \eqref{eq:volume}.
Thus $\ker h$ is nonamenable. In particular we can choose
$1\ne\gamma\in\ker h$. Since deck transformations act freely,
$\gamma v\ne v$ for every $v\in\widetilde M$. But
$\dev(\gamma v)=h(\gamma)\dev(v)=\dev(v)$, so $\dev$ is not
injective.
\end{proof}

\begin{remark}
Fried, Goldman and Hirsch \cite[Theorem~A]{FGH} proved that a
compact affine manifold with nilpotent affine holonomy is complete
if its developing map is surjective. In our example the linear
holonomy is abelian, but the affine holonomy group $G$ is
not nilpotent.

Consider the lower central series $G_1=G$, $G_{m+1}=[G,G_m]$.
Take $g,D$ as in Lemma~\ref{lem:dense} and $0\ne w\in\Lambda$.
Set $C_0=T_w$ and $C_{m+1}=[g,C_m]$. Then $C_m\in G_{m+1}$
by induction. Since $gT_vg^{-1}=T_{Dv}$, we get
\[
         [g,T_v]=T_{(D-I_3)v},\qquad C_m=T_{(D-I_3)^m w}.
\]
Since $1$ is not an eigenvalue of $D$, the map $D-I_3$ is
invertible. Thus $C_m\ne1$ for every $m$, so the lower central
series never reaches the trivial group.
\end{remark}

\begin{corollary}\label{cor:unbounded}
The simplicial volumes of closed connected oriented affine three-manifolds with
diagonal linear holonomy are unbounded.
\end{corollary}

\begin{proof}
Let $f:M\to\R/\Z$ be the fibration of Proposition~\ref{prop:top}.
For a positive integer $d$, pull it back along the $d$-fold
covering $t\mapsto dt$ of the circle. The total space is
\[
           M_d=\{(x,t)\in M\times(\R/\Z): f(x)=dt\}.
\]
Projection to $t$ gives a bundle over the circle with connected
fiber $\Sigma_7$, so $M_d$ is connected. For each $x\in M$ the
equation $dt=f(x)$ has $d$ solutions, each varying smoothly with
$x$ locally. Thus projection to $x$ is a $d$-sheeted covering
$p:M_d\to M$. The lifted affine charts have the same transition
maps, so the linear holonomy of $M_d$ is again diagonal.

With the lifted orientation, $p_*[M_d]=d[M]$. The chain map
$p_\#$ sends each singular simplex $\sigma$ to $p\circ\sigma$.
Coefficients are combined only when the composites agree as
maps of the standard simplex. The triangle inequality gives
$\|p_\# c\|_1\le\|c\|_1$. Taking the infimum over fundamental
cycles of $M_d$ and using \eqref{eq:volume} gives
\[
  \|M_d\|\ge\|p_*[M_d]\|_1=d\|M\|
       \ge\frac{8d\voct}{v_3}\longrightarrow\infty .\qedhere
\]
\end{proof}

\par\FloatBarrier

\medskip
\noindent\textbf{AI declaration.}
The author used ChatGPT-6.3 Astra (OpenAI) to construct the counterexample. The author also used it to simplify and revise the
proofs, locate references, prepare figures, and help write and edit
the manuscript. The author carefully checked and verified all
mathematical proofs and takes full responsibility for the content
and correctness of the paper.

\end{document}